\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Predicting a missing energy level in the planar Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={spin glass, Gibbs states, energy prediction, boundary entropy, link overlap}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\cen}[1]{\widetilde{#1}}
\DeclareMathOperator{\Var}{Var}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{\bfseries Predicting a missing energy level in the\\planar Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25132334}}
\begin{document}
\maketitle
\begin{abstract}
Draw a Gibbs state from a covariant metastate and a spin sample at positive temperature in the Gaussian Edwards--Anderson model on the square lattice. Subtract the spatial mean from the bond energies inside a square of side $L$. Given only this centered list, can we predict the discarded sum divided by $L$? We prove that if bond means vary among the pure components of the sampled state with positive probability, the mean-square error tends to zero for $L=2^j$ on a set of exponents of density one. On the same sizes the mean absolute fluctuations of two link observables grow faster than $L$. The proof uses the negative log probability of the observed rim spins given the internal couplings. Its gradient in the bond energies admits a common bulk approximation for all shapes. This makes the centered log probability approximately additive and gives a perimeter bound for every limiting field of tile sums. A spectral estimate then controls the prediction error on successive scales.
\end{abstract}

\section{A test for variation within a Gibbs state}

Write $Q_L=\{0,\ldots,L-1\}^2$, with internal nearest-neighbor bonds $I_L$ and $n_L=2L(L-1)$. The couplings $J$ on $\Z^2$ are independent standard Gaussians. Fix $0<\beta<\infty$, with no external field. Write $X_e(S)=S_xS_y$ for a bond $e=xy$ and spins $S_x\in\{-1,1\}$. In a Gibbs state the conditional law in each finite set given the exterior is proportional to $\exp(\beta\sum J_e X_e)$, summed over bonds meeting the set.

Draw a state $\Gamma$ from a covariant metastate given $J$, then $S$ from $\Gamma$. This means that the kernel of states commutes with translations and, under each fixed finite change $J\mapsto J+s$, is pushed forward by reweighting each state by $\exp(\beta s\cdot X)$ and normalizing it. We may symmetrize under the global spin flip. Set
\[
 m_e=\Gamma(X_e),\quad z_e=\E[m_e\mid J,S],\quad
 a_e=\E[X_e\mid\mathcal T],\quad
 \Delta=\sum_{e\in I_*}\E(a_e-m_e)^2 ,
\]
where $I_*$ consists of the two outgoing bonds at zero, and $\mathcal T$ is the intersection of the completed fields of $J$ and the spins outside growing boxes. The same prediction $a_e$ is obtained with $\Gamma$ also given, since each prediction with the exterior given is a finite pinned expectation. In particular $\E[a_e\mid J,\Gamma]=m_e$. Thus $\Delta$ measures variation of bond means in the tail decomposition within the parent state.

Our energy convention is $K_e=J_e X_e$. For $L\ge2$ let $u_L$ be the unit constant vector on $I_L$ and put
\[
 T_L=u_L\cdot K_{I_L},\qquad B_L=K_{I_L}-T_Lu_L,\qquad
 v_L=\E\Var(T_L\mid B_L).
\]
Only the centered list $B_L$ is given to the predictor. For independent standard Gaussians in place of $K$ the error would be one. In the periodic finite-volume Gibbs experiment the conditional density of the couplings given the spins contains an inverse partition function. We use its stationary limit. Total variation distance is the supremum of the absolute probability difference over events.

\begin{theorem}\label{main}
If $\Delta>0$, there is a set of integers $j\ge1$ of density one along which, for $L=2^j$,
\begin{equation}\label{v}
 v_L\longrightarrow0,\qquad
 \left\|\mathcal L(K_{I_L}+h u_L)-\mathcal L(K_{I_L})\right\|_{\rm TV}
 \longrightarrow1\quad\text{for every fixed }h\ne0 .
\end{equation}
On the same sizes each of
\begin{equation}\label{links}
 \sum_{e\in I_L} X_e z_e,\qquad
 \sum_{e\in I_L} X_e m_e,\qquad
 \sum_{e\in I_L}m_e^2
\end{equation}
has mean absolute deviation from its expectation divided by $L$ tending to infinity. This holds also for the sum of link products of two conditionally independent samples from $\Gamma$.
\end{theorem}

In particular, a positive lower bound for $v_L$, or an upper bound of order $L$ on any of these deviations, on a set of dyadic exponents of positive upper density would give $\Delta=0$. Consider the recovery error $a_0=\sum_{e\in I_*}\E(m_e-z_e)^2$. Vanishing $\Delta$ forces $a_0=0$ since $z_e$ is the best predictor from $(J,S)$ and $a_e$ is available. Recovery of the even state then follows from \cite[Section 2, proof of Theorem 2]{states}. The theorem leaves open which alternative holds at low temperature. Even removal of the recovery error leaves a small-noise rate in the site-overlap test of \cite[Theorems 6--8]{states}.

We first prove a fluctuation bound for the negative log conditional probability of the observed rim spins given the internal couplings. The key point is that the gradients for a union of tiles and for its separate tiles agree up to an error small in mean square per site. The resulting field of centered tile values in the limit satisfies simultaneous bounds for every finite union. Such discrepancy estimates are related to divergence bounds in transport, as in \cite[Theorem 1.4 and Section 2.2]{ST}. We use the elementary lattice duality directly. We deduce spectral control of the fluctuations across scales and use the derivative along the missing direction to bound the prediction error. Here the perimeter controls the limiting information, whereas the perimeter hypothesis of \cite[Theorem 1]{surface} bounds changes under resampling independent inputs.

\section{Information on the rim}

For a finite set $A$ of sites write $I(A)$ for its internal bonds and $U_A$ for its spins at sites with a neighbor outside. Write $p_A(w\mid j)$ for the conditional probability of $U_A=w$ given $J_{I(A)}=j$, and put
\[
 H_A=-\log p_A(U_A\mid J_{I(A)}),\qquad \cen H_A=H_A-\E H_A .
\]
The perimeter $p(A)$ counts bonds with one end in $A$. There are at most $p(A)$ rim sites. In particular
\begin{equation}\label{tail}
 0\le \E H_A\le p(A)\log 2,\qquad
 \Pr(H_A>p(A)\log 2+t)\le e^{-t}\quad(t\ge0)
\end{equation}
by summing the probabilities of the small atoms.

\begin{theorem}\label{rim}
For $w_L=\Var H_{Q_L}/L^2$ and each $\epsilon>0$,
\begin{equation}\label{window}
 \sup_{b\ge0}\limsup_{r\to\infty}\sum_{j=0}^b w_{r2^j}^{\,1+\epsilon}<\infty ,
\end{equation}
with $b,r$ integers. In particular $w_{2^j}\to0$ on a set of exponents of density one.
\end{theorem}

\subsection{A common approximation to the gradients}

We recall the needed facts about the gauged variables. The stationary joint law of $(J,S)$ is unique and ergodic \cite[Theorem 1]{stationary}, \cite[Section 2]{states}. It can be obtained by a limit on periodic tori. On each torus the change of variables $(J,S)\mapsto(K,S)$ gives independent $K$ and uniform $S$, with density of $K$ proportional to
\[
 \exp\left(-|k|^2/2+\beta\sum_e k_e\right)/Z(k),
\]
where $Z$ is the spin partition function. Its negative log has Hessian at least the identity by convexity of $\log Z$. Thus independence passes to the limit, and every finite list of $K$ has a density with the same lower Hessian bound. Indeed marginalizing preserves the bound by Pr\'ekopa's theorem \cite[Theorem 6]{Pre} after factoring out the standard Gaussian in the retained variables. To see smooth passage to the limit on any fixed list, divide the density by its standard Gaussian density. All derivatives of each fixed order of this ratio are bounded by constants times the ratio, uniformly in the torus, by differentiation of $1/Z$ with bounded bond products. The bounded log gradient and normalization bound the ratio above and below at zero by positive constants. Local compactness with derivatives gives the assertion. By the Brascamp--Lieb inequality we have
\begin{equation}\label{gap}
 \Var F(K)\le \E|\nabla F(K)|^2
\end{equation}
for smooth cylinder functions with bounded derivatives of first order, and the corresponding inequality for each unit direction conditional on the orthogonal projection for a finite list. See \cite[(1.3)]{CCL} for the variance inequalities.

Let $c^A,b^A$ be the predictions of $X_{I(A)},m_{I(A)}$, respectively, given $J_{I(A)},U_A$. Given even the whole parent and disorder and the exterior of the strict interior, the interior spins have the pinned Gibbs law with parameters $j,w$. Hence $c^A$ is its mean, and observing all spins of $A$ instead of just its rim does not change $b^A$. Differentiating the probability of the rim gives
\begin{equation}\label{grad}
 \nabla_j \log p_A(w\mid j)=\beta(c^A-b^A).
\end{equation}
For detail, under a change of couplings on the internal bonds, the sampled configuration has weight multiplied within its parent by the exponential tilt divided by the parent normalizer. At zero the derivative in bond $e$ is $\beta(X_e-m_e)$. Integrating a smooth test against the Gaussian density and changing variables gives \eqref{grad} weakly. All likelihoods are positive and smooth: for any full spin assignment $s$ on $A$ the conditional probability given $j$ is $2^{-|A|}$ times the Gaussian density ratio above at $k_e=j_e X_e(s)$. The conditional moments on the right admit smooth versions by the same finite tilt rule, or by using \eqref{grad} for $b^A$. In this last argument the smooth law of the rim follows by summation. Also $H_A$ is a function of $K_{I(A)}$ alone. In the sum over assignments agreeing with the actual rim, multiply each assignment by the actual spins. This leaves just a sum over assignments with plus rim, evaluated against $K$. In differentiating $H_A$ in $K_e$ multiply its derivative in $j_e$ by $X_e$.

For a bond deep in $A$, $c^A_e$ approaches $a_e$ in mean square uniformly as its distance to the complement grows. Indeed, this is the prediction with all couplings and the spins outside the strict interior given. The error is bounded by the error of the exterior prediction in a smaller box about the bond, by nesting and reverse martingale convergence. Similarly $b^A_e$ approaches $z_e$ by ordinary local approximation of $z_e$ using all spins and internal couplings in a smaller box. Consequently
\begin{equation}\label{approx}
 \partial_{K_e} H_A=-\beta X_e(a_e-z_e)+o_{L^2}(1)
\end{equation}
in the bulk, with all derivatives bounded by $2\beta$.

For a finite $D\subset\Z^2$ form the set $A_r=\bigcup_{x\in D}(rx+Q_r)$. It follows that
\begin{equation}\label{add}
 \frac1r\left(\cen H_{A_r}-\sum_{x\in D}\cen H_{rx+Q_r}\right)
 \longrightarrow0\quad\text{in }L^2 .
\end{equation}
Indeed apply \eqref{gap} to the difference. At fixed depth the fraction of bonds near the tile boundaries tends to zero, including bonds between tiles. Elsewhere the two terms of \eqref{approx} have the same leading part. Increase the depth after taking $r$ large. Centering in \eqref{add} is important since the expectation can charge the interfaces.

\subsection{From a perimeter bound to a spectral bound}

Consider the stationary fields on the tile lattice
\[
 Y^{(r)}_x=\cen H_{rx+Q_r}/r .
\]
By \eqref{tail}, along any sequence $r\to\infty$ we can take a subsequence with convergence in law on all finite sets, with convergence of second moments. Denote a limit by $Y$. For every finite $D$, \eqref{add}, \eqref{tail} and $p(A_r)=r p(D)$ imply
\begin{equation}\label{per}
 \left|\sum_{x\in D}Y_x\right|\le(\log 2)p(D)
\end{equation}
almost surely, simultaneously by countability. Moreover
\begin{equation}\label{op}
 \E\left|\sum_x d_x Y_x\right|^2\le 8\beta^2\sum_x |d_x|^2
\end{equation}
for finitely supported coefficients. Apply \eqref{gap} before the limit, using the disjoint supports of the gradients and the bound $2\beta$.

The deterministic condition \eqref{per} is related to Whyte's criterion for boundaries of bounded chains \cite[Theorem C]{Whyte}. For an inverse-square spectral condition in the setting of stationary planar point processes see \cite[Theorem 5.1]{SWY}. Here is a direct argument including the frequency zero.

Let $\nu$ be the spectral measure of $Y$, so that the left side of \eqref{op} is $\int|\sum d_x e^{ix\cdot t}|^2\,d\nu(t)$ on $[-\pi,\pi]^2$ with endpoints identified. Equivalently one can obtain $\nu$ by taking a weak limit of the measures with densities $N^{-2}\E|\sum_{x\in Q_N}Y_x e^{ix\cdot t}|^2$ against normalized Lebesgue measure. Their Fourier coefficients converge to the covariances by stationarity. By \eqref{op}, $\nu$ has density at most $8\beta^2$ against that measure, by uniform approximation of continuous functions by trigonometric polynomials. Put $\ell(t)=\sum_{i=1}^2 |1-e^{it_i}|^2$.

\begin{lemma}\label{spec}
Every such limit satisfies $\int \ell^{-1}\,d\nu\le 2(\log 2)^2$.
\end{lemma}
\begin{proof}
For any real finitely supported $f$, integrate \eqref{per} for the level sets of the positive and negative parts. This gives
\[
 \left|\sum f_xY_x\right|\le (\log 2)\sum_{x,i}|f_{x+e_i}-f_x|,
\]
where $e_i$ now denotes a coordinate unit step. Take $f$ equal on $Q_N$ to a stationary finite linear filter $F_x=\sum_y d_yY_{x+y}$ and zero elsewhere. Take expectations, divide by $N^2$ and let $N$ tend to infinity. The boundary terms cost $O(\E|F_0|/N)$. Cauchy--Schwarz gives, for real even trigonometric polynomials $P$ with coefficients $d$,
\[
 \left|\int P\,d\nu\right|\le\sqrt2(\log 2)
 \left(\int \ell P^2\,d\nu\right)^{1/2}.
\]
Use uniform approximation to take $P=(\ell+\eta)^{-1}$, $\eta>0$. Since $\ell P^2\le P$, the assertion follows by monotone convergence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rim}]
For $m=2^j$ write $D_m(s)=\sum_{k=0}^{m-1}e^{iks}$ and
\[
 b_m(t)=m^{-2}|D_m(t_1)D_m(t_2)|^2,\qquad
 W_m=m^{-2}\E\left|\sum_{Q_m}Y_x\right|^2=\int b_m\,d\nu .
\]
Write $s=\max_i|t_i|$. For $A\ge1$,
\begin{equation}\label{split}
 \int_{s>A/m} b_m\,d\nu\le C_\beta/A,\qquad
 \sum_{m=1,2,4,\ldots} b_m(t)\,\mathbf1_{\{ms\le A\}}
 \le C(1+\log A)/\ell(t)\quad(s>0).
\end{equation}
Indeed $|D_m(u)|\le\min(m,\pi/|u|)$ for $0<|u|\le\pi$. For the first estimate integrate in one coordinate on $|u|>A/m$ and use the unit integral of $|D_m|^2/m$ in the other, with the density bound. For the second sum $m^2$ geometrically up to $1/s$, then bound each remaining term by $\pi^2/s^2$. Lemma~\ref{spec} gives
\[
 \sum_{m=1,2,4,\ldots}(W_m-C_\beta/A)_+\le C'(1+\log A).
\]
Thus $\sum W_m^{1+\epsilon}$ on these sizes is bounded uniformly in the limiting field. For instance integrate the last display against $A^{-1-\epsilon}dA$ on $[1,\infty)$, taking $C_\beta\ge 8\beta^2$ so that $W_m\le C_\beta$.

For each fixed $m$, \eqref{add} gives $w_{rm}\to W_m$ along the chosen subsequence. For each finite window take a sequence approaching the limsup and extract as above. This proves \eqref{window}. To see its density consequence, for any threshold $\delta>0$ and any fixed window length, all sufficiently late windows of consecutive dyadic exponents have at most $C_{\beta,\epsilon}\delta^{-1-\epsilon}$ exceedances, independently of their length. Increase the length to obtain upper density zero. Taking thresholds $1/k$ successively gives convergence on a set of density one: start using threshold $1/k$ so late that the fraction of its exceedances in every prefix ending thereafter is at most $2^{-k}$. The removed set has density zero, by discarding finitely many initial stages and summing the remaining bounds.
\end{proof}

\section{Recovering a deleted coordinate}

Take the sizes from Theorem~\ref{rim}. Use the abbreviations $I=I_L$, $n=n_L$, $H=H_{Q_L}$, $c=c^{Q_L}$, $b=b^{Q_L}$, $u=u_L$. Put $R=\cen H/L$. As a function of $K_I$ its derivative along $u$ satisfies
\begin{equation}\label{slope}
 \partial_u R=-\frac{\beta}{L\sqrt n}\sum_{e\in I}X_e(c_e-b_e)
 \longrightarrow -\frac{\beta\Delta}{\sqrt2}\quad\text{in }L^2.
\end{equation}
Indeed replace $c,b$ by $a,z$ as in \eqref{approx} and use the mean ergodic theorem. The two outgoing expectations of $X_e(a_e-z_e)$ sum to $\Delta$, since $\E X_e a_e=\E a_e^2$ and $\E X_e z_e=\E X_e m_e=\E m_e^2$.

Apply the conditional line inequality of \eqref{gap} to $R+(\beta\Delta/\sqrt2)T_L$ given $B_L$. Its expected conditional variance tends to zero by \eqref{slope}. The expected conditional variance of $R$ alone tends to zero by Theorem~\ref{rim}. Subtract and use $\Delta>0$ to get $v_L\to0$. Under translation by $hu$, $B_L$ stays fixed while $T_L$ gains $h$. Test whether $T_L$ is within $|h|/3$ of the original predictor $\E[T_L\mid B_L]$. The two probabilities tend to one and zero. This proves \eqref{v}.

\section{Absolute deviations of the link sums}

The following argument uses a bounded function of $R$ to test even the first absolute moments. Write $j=J_I$, $U=U_{Q_L}$, $g=c-b$, and
\[
 B_2=\E[|m_I|^2\mid j,U],\qquad
 Y_1=\frac{j\cdot c-\beta(n-c\cdot b)}L,\qquad
 Y_2=\frac{j\cdot(c+b)-2\beta(n-B_2)}L .
\]
For a bounded smooth function $f$ with bounded derivative,
\begin{equation}\label{score}
 \E[Y_i f(R)]=-\E[G_i f'(R)],\qquad
 G_1=\frac{\beta c\cdot g}{L^2},\qquad
 G_2=\frac{\beta(c+b)\cdot g}{L^2}.
\end{equation}

To verify this, the joint density at fixed $U$ has log derivative $-j+\beta g$. The divergence in $j$ of $c$ is $\beta(n-|c|^2)$ by the pinned law. That of $b$ is $\beta(n-2B_2+|b|^2)$. Indeed at fixed full spin assignment in the square the derivative of a parent mean in its own coupling is $\beta(1-m_e^2)$ under the parent tilt. Reweighting the posterior by the inverse normalizer also subtracts $\beta\Var(m_e\mid j,U)$ in this derivative. Conditioning on the full assignment has the same effect on the parent as conditioning on the rim. These formulas follow by differentiating bounded finite tilts as in \eqref{grad}, including for the second moments. Integrate by parts against $c/L$ and $(c+b)/L$, using $\nabla_j R=-\beta g/L$. Gaussian decay removes the boundary terms and gives \eqref{score}.

The bulk approximations and ergodicity give
\[
 G_1\to\beta\Delta,\qquad G_2\to\beta(\Delta+a_0)
 \quad\text{in }L^1 .
\]
Here $\E[a_e z_e]=\E[a_e m_e]=\E[m_e^2]$, using measurability of $a_e$ from $(J,S)$ and prediction given $(J,\Gamma)$. Also $\E z_e^2=\E m_e^2-\E(m_e-z_e)^2$.
For fixed $\eta>0$ take $f(t)=\arctan(t/\eta)$. Since $R\to0$ in probability and the $G_i$ are bounded, \eqref{score} gives
\[
 \liminf \E|Y_i|\ge 2\beta\Delta/(\pi\eta).
\]
Now let $\eta\downarrow0$. Both variables have mean zero by the constant test.

The centered versions of $j\cdot c/L$ and $j\cdot b/L$ have bounded second moments. For the first, project $j\cdot X_I/L$ onto $(j,U)$ and use \eqref{gap} on $\sum K_e/L$. For the second, project this same sum first onto $(J,\Gamma)$ and then onto $(j,U)$, applying contraction twice. Therefore the centered versions of $c\cdot b$ and $B_2$ have mean absolute deviations growing faster than $L$. Since
\[
 c\cdot b=\E[X_I\cdot z_I\mid j,U],\qquad
 X_I\cdot z_I=\E[X_I\cdot m_I\mid J,S],
\]
the first identity following by conditioning first on all box spins, Jensen gives the claims for \eqref{links}. For two samples from $\Gamma$, condition their link sum on $(J,\Gamma,S)$ with $S$ the first sample. This gives $X_I\cdot m_I$ and proves the last assertion of Theorem~\ref{main}.

\paragraph{Scope.}
The change to equilibrium-spin coordinates also occurs in the correlated-disorder representation for symmetric bimodal bonds \cite[Section II]{Nish}. Agreement of bond means across translation-covariant Gibbs kernels in two dimensions follows from \cite[Theorem 3]{DHP}. The variation here is within a sampled state. Newman and Stein \cite[Section XII]{NS} address incongruence for the periodic metastate using fluctuations of free energy differences. The tests here use the stationary law of one spin sample and apply with arbitrary covariant parent kernels as specified in Section 1. They do not distinguish two configurations related by a global spin flip.

\end{document}